\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{navy}{HTML}{183A54}
\definecolor{accent}{HTML}{00675E}
\definecolor{slate}{HTML}{475D6A}
\usepackage[unicode,colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=navy,
  pdfauthor={Nuutti Kuosa},
  pdftitle={Pointwise bounds for sums of kth powers when k+1 is prime},
  pdfsubject={Number theory. Representations by powers and the growth question in Erd\H{o}s problem 322},
  pdfkeywords={Waring's problem, Hypothesis K, Erd\H{o}s problem 322, Vojta's inequality, rational connectedness},
  bookmarksopen=true,bookmarksnumbered=false,pdfdisplaydoctitle=true]{hyperref}
\input{glyphtounicode}
\pdftrailerid{}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\kk}{\overline{\Q}}
\newcommand{\eps}{\varepsilon}
\newcommand{\red}{\mathrm{red}}
\newcommand{\F}{\mathbb F}
\newcommand{\amb}{\PP^{k-1}}
\newcommand{\head}[1]{\par\medskip\noindent{\bfseries\color{navy}#1}\quad}
\newcommand{\nextpage}[2]{\clearpage\pdfbookmark[1]{#2}{part#1}%
  \noindent{\color{accent}\sffamily\bfseries #1}\quad{\color{navy}\Large\bfseries #2}\par\medskip}
\makeatletter
\def\ps@note{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\small\sffamily\color{slate}Nuutti Kuosa%
    \hfill Pointwise bounds for sums of powers\quad{\bfseries\color{accent}\thepage}}%
    \vskip4pt{\color{slate}\hrule height .35pt}}}%
  \let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\title{Pointwise bounds for sums of $k$th powers when $k+1$ is prime}
\author{Nuutti Kuosa}
\date{15 December 2026}
\renewcommand{\maketitle}{%
  \thispagestyle{empty}%
  \pdfbookmark[0]{Pointwise bounds for sums of kth powers when k+1 is prime}{title}%
  {\color{accent}\sffamily\small\bfseries NUMBER THEORY\enspace / \enspace RESEARCH NOTE\hfill\@date\par}
  \vspace{5pt}
  {\raggedright\color{navy}\sffamily\fontsize{21}{24}\selectfont\bfseries\@title\par}
  \vspace{3pt}
  {\sffamily\large\@author\hfill\small\href{https://orcid.org/0009-0003-4770-6289}{ORCID 0009-0003-4770-6289}\par}
  \vspace{3pt}{\color{accent}\hrule height .8pt}\vspace{3pt}}
\makeatother
\renewenvironment{abstract}{\par\begingroup\small\noindent{\color{navy}\bfseries Abstract.}\enspace}{\par\endgroup\vspace{2pt}}
\begin{document}
\maketitle
\begin{abstract}
Let $r_k(n)$ count ordered representations of $n$ as a sum of $k$ positive $k$th powers. For each fixed $k\ge4$ with $k+1$ prime, we prove $r_k(n)\ll_{k,\varepsilon}n^\varepsilon$ for every $\varepsilon>0$. This gives a negative answer to the growth question in Erd\H{o}s problem 322 for these exponents. The proof combines reduction modulo $k+1$ with the truncated Vojta inequality on a blowup of a fiber product. For $k\ge4$, we also show that the projective hypersurface $\sum_{i=1}^k X_i^k=0$ has no $\mathbb F_q$-point exactly when $q=k+1$ is prime.
\end{abstract}

\head{From one identity to two representations.} Can $k-1$ positive $k$th powers sum to a $k$th power? In 1966 Lander and Parkin \cite{LP66} found a counterexample to Euler's conjecture
\[
 27^5+84^5+110^5+133^5=144^5.
\]
In 1988 Elkies \cite[p.~825]{Elkies88} used elliptic curves to produce infinitely many primitive solutions for fourth powers. His first example and the smallest solution, found by Frye \cite[p.~834]{Elkies88}, are
\[
\begin{aligned}
  2\,682\,440^4+15\,365\,639^4+18\,796\,760^4&=20\,615\,673^4,\\
  95\,800^4+217\,519^4+414\,560^4&=422\,481^4.
\end{aligned}
\]
If $\sum_{i=1}^{k-1}a_i^k=b^k$ with positive integers $a_i,b$, then for each integer $t\ge2$,
\[
  \sum_{i=1}^{k-1}a_i^k+(tb)^k
       \ =\ (1+t^k)b^k\ =\
  b^k+\sum_{i=1}^{k-1}(ta_i)^k .
\]
Only the left side contains $(tb)^k$, since $a_i<b$. Thus infinitely many different integers have at least two representations even up to permutation. The fifth powers illustrate this construction and lie outside the theorem.

\head{How many ways can we represent one integer?} For fixed $k\ge3$ write
\[
 r_k(n)=\#\{(x_1,\ldots,x_k)\in\Z_{>0}^k:x_1^k+\cdots+x_k^k=n\}.
\]
Since $x_i\le n^{1/k}$, each count is finite. Yet $r_k(n)$ exceeds any fixed threshold infinitely often \cite[eq.~(61)]{E65}. \href{https://www.erdosproblems.com/322}{Erd\H os problem 322} asks whether it can exceed $n^c$ infinitely often for some fixed $c>0$.

\head{Theorem.} Let $k\ge4$ be fixed with $k+1$ prime. Then
\[
 \boxed{\quad r_k(n)\ll_{k,\eps} n^\eps\qquad\text{for every }\eps>0.\quad}
\]
The proof uses the rational-point case of OpenAI's truncated Vojta inequality \cite[Theorem A]{V}. We state it as (V) on page 2.

\head{Corollary for Erd\H os 322.} For each such $k$ and each $c>0$, only finitely many $n$ satisfy $r_k(n)>n^c$. Take $\eps=c/2$. For instance, $r_4(n)>1\,000$ infinitely often, whereas $r_4(n)>n^{1/100}$ only finitely often. Sam \cite{Sam} proved the quartic case in Lean. The theorem also covers $k=6,10,12,16,\dots$. The precise growth rate remains open here.

{\small\textbf{Verification.} Sutherland \cite{AS} independently checked OpenAI's Lean proof of the truncated height inequality. This article has not been verified in Lean.\par}

\nextpage{01}{Prior results and the idea of the proof}
Hardy and Littlewood's Hypothesis K \cite{HL} asks for the pointwise subpower bound. Erd\H os \cite[pp.~224--225]{E65} uses positive bases, recalls the cubic obstruction and expresses doubt about higher exponents. For fixed $k$ the bound is equivalent to the finiteness statement on page 1. For the converse, set $c=\eps$ and absorb the finitely many exceptions into the constant. Determining the order of growth, also asked in \cite{Bloom}, is a finer question.

\head{Counting conventions.} The early papers \cite{E36,CP} allow zeros. For a fixed set of $j$ zero coordinates, replacing each zero by one gives an injection. Thus the ordered count $r_k^0$ allowing zeros satisfies
\[
 r_k(n)\le r_k^0(n)\le\sum_{j=0}^k\binom{k}{j}r_k(n+j).
\]
Changing the ordering convention costs at most $k!$. For some $c_k>0$ we have $r_k(n)>n^{c_k/\log\log n}$ along a sequence \cite[eq.~(61)]{E65}. This lower bound tends to infinity, yet its exponent tends to zero. It eventually lies below $n^c$ for every fixed $c>0$. For cubes, Mahler \cite{Mahler} obtains $r_3(t^{12})\gg t$ along a sequence.

\head{Two routes to the quartic case.} Sam's Lean proof \cite{Sam} uses an ultrafilter to pass from large sets of representations to a limit and rules out the resulting families by lifting a quartic relation from a residue field. The theorem \texttt{quartic\_subpower} already refutes the universal assertion in \cite{FC}. We give a geometric proof that applies to an infinite family of exponents.

Our argument starts with two primes playing different roles. The first is fixed. Modulo 5 each fourth power is 0 or 1, so a sum of four of them can vanish only if they all vanish. The same observation works modulo $p=k+1$ whenever $p$ is prime. It rules out a geometric obstruction on the boundary (pages 3--5).

The second prime can vary with $n$. If there are sufficiently many representations, many agree modulo a suitably chosen prime. We put them in a product and measure their proximity to the diagonal. The coefficient of this contribution grows with the number of factors. Meanwhile, dividing each tuple by its greatest common divisor leaves a sum of powers dividing $n$. The truncated count charges each prime dividing $n$ at most once across the entire product. This imbalance drives the argument on pages 6--10.

\head{The exceptional locus.} Under weak Bombieri--Lang, Davidson and Wooley \cite[Theorem 1.1 and Remark 4.2]{DW} prove the mean-square estimate $K^*$ and a pointwise bound off a fixed hypersurface. See also \cite[Theorem 1.7]{DWS} for systems. A mean-square bound alone permits sparse large values. The one-equation criterion in \cite[Theorem 1.1]{CD} needs critical codimension at least $2k-1$, while our form has codimension $k$. Marmon \cite{Marmon} studies four summands with variable exponent.

\head{Arithmetic input (V).} We use the rational-point case of \cite[Theorem A]{V}, cf.\ \cite[Conjecture 2.3]{V0}. For a smooth projective geometrically integral $Y/\Q$, a reduced effective divisor $D$ with geometric normal crossings, a big line bundle $A$ and rational $\eta>0$, there is a proper closed $Z\supset D$ such that
\begin{equation}
 h_{K_Y+D}(y)\le N^{(1)}(D,y)+\eta h_A(y)+O(1)
 \quad\text{for } y\in Y(\Q)\setminus Z. \tag{V}
\end{equation}
Take $K=F=\Q$ and degree bound one in that theorem, so $d(F)=0$. Heights are logarithmic. On a fixed proper model away from finitely many primes, $N^{(1)}$ counts $\log p$ once per prime of contact, including crossings. Model changes cost $O(1)$. The paragraph following Theorem A permits arbitrary Weil heights up to $O(1)$. The dimension is arbitrary but fixed.

\nextpage{02}{What reduction modulo a prime excludes}

Fix $k\ge4$ and let $F=\sum_{i=1}^k X_i^k$ and $B=\{F=0\}\subset\amb$. Here $K_{\amb}+B\sim0$. Theorem A has no log general type hypothesis. Its restriction to pairs of log general type already suffices here. On a positive-dimensional $Y$ as in (V), choose a general smooth $H$ in a sufficiently ample system over $\Q$, transverse to the strata of $D$, with $K_Y+D+H$ big. Apply (V) to $D+H$. Outside the enlarged exceptional set, including $H$,
\[
 N^{(1)}(D+H,y)\le N^{(1)}(D,y)+N^{(1)}(H,y)
 \le N^{(1)}(D,y)+h_H(y)+O(1).
\]
The last bound follows from the height decomposition for the effective divisor $H$. The same $h_H$ occurs on the left of (V) for $D+H$ and cancels.

\head{General reduction.} By (V), failure of the bound on page 1 forces a geometrically integral $\Q$-subvariety of $B$ of dimension at most $k-3$ with geometrically rationally connected resolution. We prove this on pages 4--10. For $k=8$ we exclude points and curves with such a resolution, leaving dimensions two through five.

Call a smooth projective geometrically integral $\Q$-variety RC if it is rationally connected over $\overline{\Q}$. Include dimension zero. Consider the condition
\[
  \text{No RC variety of dimension at most $k-3$ admits a $\Q$-morphism to $B$.}
  \tag{R}
\]
For odd $k$, the point $[1:-1:0:\cdots:0]\in B(\Q)$ already violates (R) in dimension zero.

Condition (R) equivalently says that $B$ contains no geometrically integral $\Q$-subvariety of dimension at most $k-3$ with RC resolution. Indeed, resolve the rational map to a resolution of the image. Rational connectedness passes to a dominant image of a smooth RC variety by connecting general points, and is birationally invariant for smooth projective varieties in characteristic zero.

\head{Lemma 1.} If $p=k+1$ is prime, (R) holds, even without the dimension bound.

\head{Proof.} Use the model $\mathcal B\subset\PP^{k-1}_{\Z_p}$ defined by $F$. For a prospective $\F_p$-point, each nonzero coordinate contributes $1$ to $F$ by Fermat's little theorem. Their number lies between $1$ and $p-1$. Thus
\[
                          \mathcal B(\F_p)=\varnothing.
\]
Suppose $R$ is RC with a morphism to $B$. Over $\Q_p$ take the schematic closure of its graph in $\PP^a_{\Z_p}\times_{\Z_p}\mathcal B$ for a projective embedding $R\hookrightarrow\PP^a$. This is projective and flat over the discrete valuation ring by torsion-freeness. It is a model of $R_{\Q_p}$ and still maps to $\mathcal B$.

Over an algebraically closed extension, rational connectedness in characteristic zero gives $\mathrm{CH}_0=\Z$ by degree. Recall the coniveau argument \cite[proof of Corollary 1.2]{E06}. Over the function field of the geometric variety the generic point and a fixed geometric point become rationally equivalent after extension to an algebraic closure. The equivalence descends to a finite extension and the norm kills their difference by a nonzero integer. Localization then writes a nonzero multiple of the diagonal as a constant correspondence plus a cycle supported on $H\times R$ for a proper closed $H$. Acting from the second factor to the first, the constant term kills positive-degree cohomology and the remaining image is supported on $H$. For positive-dimensional $R$ we may enlarge $H$ to a divisor defined over $\Q_p$ by taking a containing divisor over a finite extension and the union of its conjugates. For a point the cohomology in question vanishes. Thus all positive-degree geometric $\ell$-adic cohomology, $\ell\ne p$, has coniveau at least one.

Esnault \cite[Theorem 1.1]{E07} and Esnault--Xu \cite[Theorem 1.1]{EX} now give an $\F_p$-point on the special fiber of this very model. Its image contradicts the displayed emptiness. No regularity of the graph closure is needed. \hfill$\square$

\nextpage{03}{A logarithmic section on each fixed variety}

{\bfseries\color{navy}Lemma 2.} Assume (R). Let $S\subset\amb$ be a closed geometrically integral $\Q$-subvariety of positive dimension $d$, with $S(\Q)$ Zariski dense and $S\not\subset B$. There is a smooth projective resolution $g:T\to S$ over $\Q$ with $D=(g^{-1}B)_{\red}$ geometrically simple normal crossings and
\[
                        H^0(T,a(K_T+D))\ne0 \quad\text{for some }a\ge1.         \tag{1}
\]
\head{Proof.} For $S=\amb$ use $K_{\amb}+B\sim0$. Otherwise $d\le k-2$. Take a log resolution and separate all conjugate components before running the minimal model program. Blow up the closed geometric boundary strata of codimension at least two in order of increasing dimension. At each stage the strict transforms of strata of the same dimension are disjoint, since their intersections were treated earlier. Their union is Galois invariant, so each blowup is defined over $\Q$.

In local normal crossing coordinates these blowups give the barycentric subdivision. Each resulting boundary component corresponds to an original stratum, including the original divisors. Intersecting components correspond to nested strata. Distinct Galois conjugates have the same dimension and cannot be nested. They are disjoint, so each prime component of $D$ over $\Q$ is smooth.

\head{Replace the boundary for the minimal model program.} Write $P=g^*B=\sum m_iD_i$ with $D_i$ the prime components. It is big and basepoint-free, as $g$ is birational onto $S$ and $B$ is ample and basepoint-free on the ambient space. Take a general $P'\in|P|$ over $\Q$ transverse to all strata and a rational $0<t<1/\max m_i$. Then
\[
 \Delta=D-tP+tP'\ \sim_{\Q}\ D .
\]
This is a big effective boundary with all coefficients less than one and simple normal crossings geometrically. In particular $(T,\Delta)$ is Kawamata log terminal (klt).

If $K_T+D$ is pseudoeffective over $\C$, the nonvanishing theorem of Birkar, Cascini, Hacon and McKernan \cite[Theorem D]{BCHM} applied to $(T,\Delta)$ gives an effective divisor $\R$-linearly equivalent to $K_T+D$. Fix the finite list of principal divisors in such an equivalence. Effectivity gives a nonempty rational polyhedron in their coefficients and hence a rational solution. Clear denominators and use base change of global sections to obtain (1) over $\Q$.

\head{The alternative.} If $K_T+D$ fails to be pseudoeffective over $\C$, the same holds over $\Q$, since scalar extension preserves pseudoeffectivity. Run the $K_T+\Delta$ minimal model program with ample scaling over $\Q$. Lyu--Murayama \cite[Theorem A(0), Lemma 21.3 and Corollary 21.9(ii)]{LM} applies since $T$ is smooth, $\Delta$ is big and klt and we can choose a good scaling divisor. The bigness condition there holds with $c=0$. This gives finitely many steps and a Mori fibration $q:Y\to Z$ of positive relative dimension. Denote strict transforms by subscripts.

Every step is also negative for $K+D$, by $\Q$-linear equivalence on each model. In particular $-(K_Y+D_Y)$ is relatively ample. The $\Q$-factoriality needed here is over the ground field. The signed relative ampleness on each side of a flip persists after scalar extension, even if the relative Picard number increases. No step extracts a divisor. A rational function $u$ with $\operatorname{div}_T(u)+mD\ge0$ therefore satisfies $\operatorname{div}_Y(u)+mD_Y\ge0$. This gives an injection of section spaces for all sufficiently divisible $m$, hence $\operatorname{vol}(D_Y)\ge\operatorname{vol}(D)>0$. All models are geometrically integral by birationality to $T$.

\nextpage{04}{Keeping the argument over the ground field}

\head{Select one horizontal component.} A big divisor on $Y$ restricts to a big divisor on a general fiber of $q$, by writing it up to $\Q$-linear equivalence as ample plus effective. Thus there is a $\Q$-prime $C_Y$ of $D_Y$ dominating $Z$. Let $C$ be its strict transform on $T$. For rational $0<\tau\ll1$ put
\[
                        \Gamma=C+(1-\tau)(D-C).
\]
Since conjugates of $C$ are disjoint, $(T,\Gamma)$ is geometrically purely log terminal (plt). The entire finite sequence just chosen still has the required signs for $K+\Gamma$. Indeed its transforms are $\Q$-Cartier over $\Q$. At $\tau=0$ the negative of the log canonical divisor is relatively ample on each contracting side and on the final Mori fibration, and the log canonical divisor is relatively ample on each flipped side. Relative ampleness is open and there are only finitely many conditions.

To check geometric plt, work over $\C$ on a common resolution of each step \cite[Lemmas 3.38 and 3.39]{KM}. The old pullback of $K+\Gamma$ minus the new one is exceptional over the new model. It is anti-nef over that model by the contraction signs, so the negativity lemma makes it effective. Discrepancies therefore do not decrease. Any divisor exceptional over $Y$ was exceptional over $T$ or was contracted from $T$. In the latter case its initial coefficient was less than one, since every conjugate of $C$ survives. Thus its discrepancy is $>-1$ in either case, and
\[
                 \lfloor\Gamma_Y\rfloor=C_Y,\qquad
                 -(K_Y+\Gamma_Y)\ \text{is $q$-ample}.
\]

\head{Pass to a rational fiber.} The dominant rational map from $T$ gives dense rational points on $Z$. Since $q_*\mathcal O_Y=\mathcal O_Z$, the geometric generic fiber is connected, and it is normal in characteristic zero. Shrink to a smooth open over $\Q$ with normal integral geometric fibers. Restricting a log resolution with all strata smooth over this open gives plt pairs on the fibers, and adjunction preserves the log Fano inequality. By generic flatness and the fiber dimension theorem, we may discard vertical components and arrange that horizontal divisors have geometrically reduced fibers sharing no components. We also arrange that the isomorphism locus of $C_Y\dashrightarrow C$ is dense on each fiber of $C_Y$.

Since $C_Y$ dominates $Z$, shrink once more so that every fiber of $C_Y\to Z$ has dimension $\dim C_Y-\dim Z=d-1-\dim Z$. Choose $z\in Z(\Q)$ in this open. On $G=(Y_z)_{\C}$ put $\Theta=\Gamma_Y|_G$. Its log canonical centers are precisely the components of $W=\lfloor\Theta\rfloor=(C_Y)_{z,\C}\ne\varnothing$ by plt. They are disjoint, since an intersection would contain a smaller center \cite[Theorem 9.1(2)]{Fuj}. By \cite[Theorem 8.1]{Fuj} with Cartier divisor zero and $-(K_G+\Theta)$ ample, constants surject onto $H^0(W,\mathcal O_W)$. With $s$ disjoint components this would give a surjection $\C\to\C^s$, so $s=1$. Thus $(C_Y)_z$ is geometrically integral and $W$ is the unique minimal center. If $\dim W>0$, subadjunction \cite[Theorem 1.2]{FG} gives an effective $\Q$-divisor $\Theta_W$ with $(W,\Theta_W)$ klt and $K_W+\Theta_W\sim_{\Q}(K_G+\Theta)|_W$. Thus $-(K_W+\Theta_W)$ is ample.

\head{Return to a smooth model.} Resolve the graph of $(C_Y)_z\dashrightarrow C\to B$ over $\Q$, obtaining $R\to B$. The graph is defined over $\Q$ because both maps are. We use $\Theta_W$ only over $\C$. If $\dim W>0$, take two general points of $R_{\C}$ over the isomorphism locus of $R_{\C}\to W$. One rational curve in $W$ joins their images \cite[Theorem 1]{Zhang}. Its normalization $\PP^1$ lifts over this open locus and then everywhere by properness, joining the original points. Rational connectedness of $R_{\C}$ implies that of $R_{\kk}$ \cite[Theorem 1.3.4(3)]{Abr}. In dimension zero $R$ is a rational point. Thus $\dim R=d-\dim Z-1\le k-3$, contradicting (R). \hfill$\square$

\nextpage{05}{Choosing the smallest possible dimension}

Fix $k\ge4$ satisfying (R) and suppose that the bound displayed on page 1 fails for this $k$. Distinct solutions for any fixed $n$ give distinct directions in $\amb$ by positivity and homogeneity. Among $r\in\{0,1,\ldots,k-1\}$ choose the least for which there are fixed $e\ge1,\ \alpha>0$, integers $n_j\to\infty$ and geometrically integral $\Q$-subvarieties $W_j\subset\amb$ of dimension $r$ and degree at most $e$, each containing a set $\mathcal P_j$ of at least $n_j^\alpha$ directions of solutions for $n_j$. Taking $\amb$ shows existence. Distinctness gives $r\ge1$.

\head{Consequence of minimality.} For every fixed $M$ and $\beta>0$, eventually every proper closed subset of $W_j$ of degree at most $M$ contains fewer than $n_j^\beta$ directions from $\mathcal P_j$. Here degree means the sum of geometric component degrees. Otherwise a geometric component of smaller dimension contains at least $n_j^\beta/M$ such points on a subsequence. If it is not defined over $\Q$, intersect with a distinct Galois conjugate. All its rational points persist and degree stays bounded by B\'ezout. After selecting a component again and repeating at most $k-1$ times we obtain a contradiction to minimality, allowing a smaller positive exponent.

\head{Parameters of controlled height.} Let $V$ be the space of degree $e$ forms in $k$ variables. The forms vanishing on $\mathcal P_j$ are exactly $I(W_j)_e$ for large $j$, by the preceding observation and B\'ezout. Their common zero set is $W_j$. For $r<k-1$ and a point outside $W_j$, project to $\PP^{r+1}$ from a general linear center. The fiber through the given point misses $W_j$ by dimension, and the image of $W_j$ is a hypersurface of degree at most $e$. Pull its equation back and raise the degree if needed by a power of a linear form nonzero at the point. In codimension one take the identity projection.

After a subsequence the subspaces $I(W_j)_e$ define points $s_j$ on a single Grassmannian. Use its Pl\"ucker height $h_L$. The annihilator is spanned by evaluation vectors, each of height $\le(e/k)\log n_j+O_e(1)$. Indeed, $x_i\le n_j^{1/k}$. Taking at most $\dim V$ such rows and their minors gives a constant $C_0$ with
\[
 h_L(s_j)\le C_0\log n_j .
\]
Choose an irreducible closed locus $T_0$ of smallest dimension containing infinitely many terms, and restrict to that subsequence. Every fixed proper closed subset now contains only finitely many terms. Density of rational points gives geometric integrality of $T_0$.

\head{A fixed family.} On $T_0\times\amb$ consider the incidence cut out by the forms in each parameter subspace. Take the reduced generic fiber and its closure. After removing vertical components by shrinking to a smooth dense open $U$, its fibers have the same supports as the incidence fibers. The reduced generic fiber is geometrically reduced in characteristic zero. Shrink again to obtain a flat projective family with geometrically reduced fibers by generic flatness and openness of geometric reducedness.

At the selected parameters these fibers are precisely the $W_j$. Geometric integrality and dimension $r$ hold on a dense set, hence on an open after a further shrinking by constructibility. Write $W_s$ for the resulting fibers. At every step the discarded closed subset of $T_0$ is fixed, so at most finitely many indices are lost. In particular no uniformity in a varying exceptional locus is being assumed.

\nextpage{06}{From a fixed image to a moving fiber}

Let $S\subset\amb$ be the closure of the image of the family of the $W_s$. It is geometrically integral, and $S\not\subset B$. Moreover, $S(\Q)$ is Zariski dense. Otherwise a fixed homogeneous equation nonzero on $S$ would vanish on all the selected directions. By minimality and B\'ezout it would vanish identically on every sufficiently late $W_j$. These fibers have dense union in the family by openness of the flat projection and density of their parameters, a contradiction.

Apply Lemma 2 to $S$, using $g_T:T\to S$ for its resolution and $D_T$ for the reduced inverse boundary. Put $d=\dim S$. The generic $W_s$ meets the isomorphism locus of $g_T$. Resolve the induced rational map to $T$ on the generic fiber together with the inverse boundary, and spread out. After shrinking $U$ this gives
\[
  f:X\to U,\qquad h:X\to T,\qquad g=g_T\circ h:X\to\amb,\qquad D_X=(g^{-1}B)_{\red}.
\]
Here $f$ is smooth projective of relative dimension $r$, $h$ is dominant, $g$ is birational onto $W_s$ on each fiber, and $D_X$ has relative geometric simple normal crossings. These properties follow from resolution in characteristic zero and generic smoothness applied also to the strata.

Over an open of the incidence variety the resolution is an isomorphism. Its complement cuts out proper closed subsets of bounded degree on the $W_j$, by shrinking the base and using fixed equations in projective coordinates. By minimality we discard fewer than $n_j^{\alpha/2}$ directions, leaving at least $\tfrac12 n_j^\alpha$ with unique rational lifts.

\head{The differential argument.} The pullback of a local equation of $D_T$ is a unit times a monomial in boundary parameters. Thus $h$ pulls logarithmic forms back to logarithmic forms. Filter $\Omega_X^d(\log D_X)$ by the number of differentials from $U$. At least $d-r$ base factors are needed by relative dimension. Projection to that first graded piece gives a map
\[
 h^*\omega_T(D_T)\longrightarrow f^*\Omega_U^{d-r}\otimes\omega_{X/U}(D_X).
\]
It is nonzero generically. The differential of $h$ has rank $d$ by dominance and rank $r$ on vertical vectors since the resolution is birational on the fibers. Evaluate on $r$ vertical vectors and $d-r$ additional vectors completing a basis of the image.

Take the $a$-th tensor power and apply it to a nonzero section from (1). Dominance of $h$ and generic nonvanishing of the map ensure that the resulting section remains nonzero on the generic fiber. There the base differential factor is a fixed vector space over $\Q(U)$. At least one coordinate of the section in any basis of this space is nonzero. Projecting to that coordinate gives, for the generic point $\xi$ of $U$,
\[
          H^0(X_\xi,a(K_{X_\xi}+D_{X,\xi}))\ne0.                 \tag{2}
\]
This argument works whether the family sweeps out $\amb$ or a proper subvariety. For a constant family $d=r$, so the base differential factor is already one-dimensional.

\nextpage{07}{The cost of a common reduction}

Set $b=\dim T_0$ and use the ample Pl\"ucker bundle $L$ on $T_0$. Fix a projective embedding $X\hookrightarrow U\times\PP^N$ over $U$, increasing $N$ to at least one. Choose $\delta>0$ with $\delta N<\alpha/2$. Only now choose $m$ large enough that $c=(m-1)r\ge2$ and
\[
  (c-1)\delta > 2+(b^2+1)C_0 . \tag{3}
\]
All constructions from this point on use this one fixed $m$.

\head{The product.} Take the closure of the geometrically integral generic fiber of $X^m_U$ in a projective compactification over $T_0$ and resolve, retaining the maps to $T_0$ and $(\amb)^m$. Write $f_m:Y\to T_0$ for the resulting smooth projective total space over $\Q$ with its map to the base, and $g_i$ for the coordinate maps. Arrange that
\[
 D_Y=\Big(\bigcup_{i=1}^m g_i^{-1}(B)\Big)_{\red}
\]
has geometric simple normal crossings. Take a graph closure and a log resolution, retaining $Y_U\setminus D_Y\simeq (X\setminus D_X)^m_U$ after shrinking $U$. On the generic fiber we obtain a smooth birational model of the product. A logarithmic top form on the product pulls back with at most logarithmic poles on the reduced inverse boundary, as follows again by pulling back local monomials. The same holds for any tensor power of such forms.

Taking the external product in (2) shows that the direct image of $\mathcal O_Y(a(K_Y+D_Y))$ has positive generic rank, since the base canonical factor is trivial on the generic fiber. By Dutta--Murayama \cite[Theorem A]{DM}, applied to the absolute divisor $a(K_Y+D_Y)$ on the log canonical pair $(Y,D_Y)$, its twist by $L^{a(b^2+1)}$ is generically globally generated. Thus
\[
  a\big(K_Y+D_Y+(b^2+1)f_m^*L\big)
\]
has a nonzero section. Apply the theorem over $\C$ and descend existence by base change. One may use the normalization of $T_0$, since the dominant map from $Y$ factors through it and the pullback of $L$ remains ample. For $b=0$ use (2) directly. Crucially, the coefficient $b^2+1$ is independent of $m$.

\head{The diagonal.} Over $U$ off the boundary, blow up the relative small diagonal. Extend this operation projectively by blowing up its closure and resolving the pair, leaving the indicated smooth blowup untouched. Write $\pi:Y'\to Y$ for the resulting morphism and $D'=(\pi^{-1}D_Y)_{\red}$ for the boundary, now with geometric simple normal crossings. Let $E$ be the strict transform of the exceptional divisor over the open diagonal. Its generic point lies outside $D'$. Then
\[
 K_{Y'}+D'\ \ge\ \pi^*(K_Y+D_Y)+(c-1)E . \tag{4}
\]
Indeed the relative diagonal has codimension $c$ and generic point off $D_Y$. For other exceptional divisors centered inside $D_Y$, log canonicity gives discrepancy at least $-1$ and the reduced boundary $D'$ adds one. For centers outside $D_Y$ smoothness gives nonnegative discrepancy. Nonexceptional coefficients cancel. Equivalently one can pull back local logarithmic top forms. The term in (4) uses only the strict transform $E$, so no extra coefficient is asserted above boundary intersections.

\nextpage{08}{Why every large cluster is exceptional}

On $Y'$ take $A$ to be the pullback of $L\boxtimes\mathcal O(1,\ldots,1)$ from $T_0\times(\amb)^m$. It is big since the map to its image is generically finite and pullback injects the sections of every power of the ample bundle on the image. Choose rational $\eta>0$ with $\eta(C_0+m/k)<1$. Fix a proper model for the count and apply (V) once to $(Y',D')$. Combine it with (4) and the section on page 8. Heights of effective divisors are bounded below off their supports. Hence, outside a fixed proper closed subset of $Y'$,
\[
 (c-1)h_E(y)
 \le N^{(1)}(D',y)+(b^2+1)h_L(s)+\eta h_A(y)+O(1). \tag{5}
\]
Include in the exceptional set the supports needed for these height inequalities, the boundary and $E$. For tuples over $s=s_j$ with image directions in $\mathcal P_j$, one has
\[
 h_A(y)\le(C_0+m/k)\log n_j+O(1),\qquad
 N^{(1)}(D',y)\le\sum_{p\mid n_j}\log p+O(1)\le\log n_j+O(1).
\]
For a primitive representative $u$ one has $F(u)=n_j/\gcd(x_i)^k\mid n_j$. The inclusion $\operatorname{Supp} D'\subseteq\bigcup_i(g_i\pi)^{-1}B$ persists on models after excluding finitely many primes. Thus a contact forces $p\mid n_j$, even for a component vertical over $T_0$. We never add the whole inverse image of the excluded base locus.

\head{Choosing a prime.} With $m$ fixed, let $U_{\rm good}$ be a nonempty open over $\Q$ where the product and blowup identifications hold. Choose an integral homogeneous form $J$ in Pl\"ucker coordinates such that $\varnothing\ne U_J=T_0\cap D_+(J)\subseteq U_{\rm good}$. Restrict to $U_J$, losing only finitely many $s_j$. Now choose an integer $M\ge1$ so that the smooth family, embedding, maps, open identifications and diagonal blowup spread out over this entire principal open over $\Z[1/M]$.

Evaluate $J$ on primitive integral coordinates of $s_j$. By page 6,
\[
 \log |M n_j J(s_j)|\le (1+C_0\deg J)\log n_j+O_m(1).
\]
Each prime divisor in $[n_j^\delta,2n_j^\delta]$ contributes at least $\delta\log n_j$, excluding only $O_{m,\delta}(1)$ primes there. The prime number theorem supplies a remaining $p_j$ before any residue class is selected.

\head{Reduction on the resolved family.} Reduce the surviving lifts in $X_{s_j}$ at $p_j$, using properness over the good base open. At most $O(p_j^N)$ classes occur. The largest class gives a set $\mathcal A_j$ of directions with
\[
 |\mathcal A_j|\gg n_j^{\alpha-\delta N}.
\]
An $m$-tuple from this class which is not constant has a unique lift to $Y'$ over the open off the diagonal and boundary. Over the local ring $\Z_{p_j}$ both the product of the individual lifts and the image of the extended tuple in the original product agree on the generic point. They agree on the closed point by separatedness. The reduction lies on the relative diagonal and is off the boundary since $p_j\nmid n_j$. On this open the map is the blowup, so $\mathcal I_{\rm diag}\mathcal O_{Y'}=\mathcal O_{Y'}(-E)$ and the pulled-back ideal vanishes modulo $p_j$ along the tuple.

The local height of $E$ at $p_j$ is at least $\log p_j$ in the model metric. Other good primes contribute nonnegatively and the finitely many remaining local heights have fixed lower bounds off $E$ by compactness. Hence $h_E(y)\ge\delta\log n_j-O(1)$. For a nonexceptional tuple, (5) would give
\[
  (c-1)\delta\log n_j\le\big(2+(b^2+1)C_0\big)\log n_j+O(1),
\]
contradicting (3) for large $j$. Every such tuple is therefore exceptional.

\nextpage{09}{The dimension drop and the conclusion}

Let $W^{[m]}$ be the closure of the image of $Y'$ in $T_0\times(\amb)^m$. This is integral and has the same dimension as $Y'$. The image of the fixed exceptional set in (5) is closed by properness, and its dimension is smaller. Add the locus of constant tuples, also proper. Call the union $Z_m$. By construction
\[
  \{s_j\}\times\mathcal A_j^m\ \subseteq\ Z_m.
\]
Over a dense open of $T_0$ we have $W^{[m]}_s=W_s^m$ as sets, since the two closed families agree generically. The generic fiber of $Z_m$ is empty or has dimension less than $mr$. By upper semicontinuity for the projective map $Z_m\to T_0$, the locus where the fiber has dimension at least $mr$ is a fixed proper closed subset. Hence $Z_{m,s_j}\subsetneq W_j^m$ for all large $j$. This imposes no new condition on $p_j$.

Choose from a fixed finite collection of multihomogeneous equations of $Z_m$ one that is nonzero on $W_j^m$ after specialization. Its degrees in all point variables are bounded independently of $j$.

\head{Interpolation.} For each point slot take the vector space of restrictions to $W_j$ of forms of the corresponding degree. Their tensor product injects into the sections on $W_j^m$ by the external product formula for $H^0$. If evaluation on $\mathcal A_j$ were injective on each individual space, the tensor product of the evaluations would still be injective. This is impossible since our chosen equation vanishes on $\mathcal A_j^m$ and is nonzero on $W_j^m$. A single form of bounded degree thus cuts a proper subset of $W_j$ containing $\mathcal A_j$. B\'ezout bounds its degree uniformly. Since $\alpha-\delta N>\alpha/2$, this contradicts minimality on page 6 and proves the bound under (R). Lemma 1 now gives the theorem. \hfill$\square$

\head{Consequence for six summands.} At $k=6$, Lemma 1 with $p=7$ excludes all RC sources, including surfaces and threefolds. This is the first exponent in our range beyond the quartic case. The proof needs (V) on a model of the fiber product. Applying it only to the sextic boundary or to the space of directions would not supply the estimate on page 9.

\bigskip\hrule\medskip
\pdfbookmark[2]{Eight powers and the curve obstruction}{octic}{\color{navy}\Large\bfseries Eight powers and the curve obstruction}\par
For $k=8$ a point over $\Q$ on $B$ is impossible over $\R$. We can also exclude a geometrically rational curve over $\Q$, even a curve with no rational points.

\head{Local test.} Take $K=\Q_2(i)$, $\pi=1+i$, $v(\pi)=1$, so $v(2)=2$. The units modulo $\pi^3$ are represented by $1,-1,i,-i$, since these have pairwise distinct residues and there are four unit classes. Thus each unit $u$ has $u^8\equiv1\bmod\pi^8$, by squaring three times from $u/\zeta\equiv1\bmod\pi^3$ for a fourth root of unity $\zeta$. Nonunit eighth powers vanish modulo $\pi^8$. Scale a putative point to have integral coordinates with at least one unit. The number of units, between one and eight, must be divisible by $16$. Hence $B(K)$ is empty.

\head{Why every conic is detected.} A smooth projective geometrically integral genus-zero curve over $\Q$ is a conic. Diagonalize over $\Q_2$. Up to squares the coefficients belong to $\{\pm1,\pm2,\pm5,\pm10\}$, by the square criterion for odd $2$-adic units. Over $K$ the signs are immaterial. Two equal classes give an isotropic point. Any three distinct classes among $1,2,5,10$ can be taken to $1,2,5$ by a common scalar and permutation, modulo squares and signs. Then $(\sqrt{-7},1,1)$ is isotropic since $-7\equiv1\bmod8$. Thus the normalization of a geometrically rational curve on $B$ defined over $\Q$ would give a point of $B(K)$, a contradiction.

This obstruction depends on the quadratic extension. In the unramified quadratic extension of $\Q_2$, a primitive cube root $\omega$ exists by Hensel's lemma. The point $(1:\omega:\omega^2:0:\cdots:0)$ lies on $B$, since $1+\omega^8+\omega^{16}=0$.

\nextpage{10}{The limits of the finite-field test}
\begingroup\fontsize{10.4}{12.1}\selectfont\setlength{\parskip}{3pt}\setlength{\medskipamount}{4pt}\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}
For $k=8$, a violation of the bound requires an RC obstruction of dimension $2$ through $5$. Changing the residue field cannot exclude them by the empty reduction test.

\head{Finite-field criterion.} For the standard model, $k\ge4$ and $q=p^f$ with $p$ prime,
\[
                 \mathcal B(\F_q)=\varnothing
                 \quad\Longleftrightarrow\quad q=p=k+1 .
\]
This criterion gives no converse to the growth theorem.

\head{Proof.} Fermat's little theorem gives the reverse implication. Emptiness forces $p>k$ since $p$ ones sum to zero. Write $H=(\F_q^\times)^k$, $h=|H|=(q-1)/\gcd(k,q-1)$ and $A=H\cup\{0\}$. Let $jA$ denote sums of $j$ elements of $A$, with $0A=\{0\}$. Emptiness means $(k-1)A$ misses $-H$. The sets $jA$ are nested. If $jA=(j+1)A$ for some $0\le j\le k-2$, adding $A$ repeatedly gives $(k-1)A=(p-1)A$, which contains $-1$. Each step therefore adds at least one nonzero $H$-orbit of size $h$, since $H$ preserves each set. Thus
\[
  1+(k-1)h\le |(k-1)A|\le q-h,\qquad kh\ge q-1 .
\]
Equality holds throughout. If $h=1$, then $q=k+1$ and $p>k$ gives $p=q$. Otherwise $h>k$, since all elements of a nontrivial $H$ sum to zero.

Every increase is exactly $h$. Hence $|2A|=1+2h$, so $2A=A\cup uH$ for some $u\notin A$. Put $t=u^h$. For $x\in H$ we have $1+x\in H\cup uH$, since $-1\notin H$. Thus $(1+x)^h\in\{1,t\}$. As $H$ consists of the $h$ distinct roots of $X^h-1$,
\[
 X^h-1\ \mid\ (1+X)^{2h}-(1+t)(1+X)^h+t .
\]
Write $B_i=\binom{2h}{h+i}$ in $\F_p$. The degrees $0,1,2$ are distinct modulo $h$ since $h>2$, and $p\nmid 2h$ since $p>k\ge4$ and $kh=q-1$. The first three remainder coefficients give
\[
 B_0=t,\quad B_1=h(t-1),\quad 2B_2=(1+t)h(h-1)-2h(2h-1).
\]
Now $(h+1)B_1=hB_0$ gives $ht=h+1$ and $B_1=1$. Hence $2B_2=-2h^2+h-1$. Substitution in $2(h+2)B_2=2(h-1)B_1$ gives $h(h+1)(2h+1)=0$, so $(k-1)(k-2)=0$ in $\F_p$ after multiplication by $-k^3$, since $kh=-1$. This contradicts $4\le k<p$. Neither recurrence requires division by $h+1$ or $h+2$.~$\square$

\head{Two alternatives.} For $h>k$ over a prime field, $|2A|=2h+1\le p-2$ makes $A$ an arithmetic progression by Vosper \cite[Theorem 1.7]{Yap}. Its elements sum to zero and $|A|<p$, so it is centered at zero, contradicting $-1\notin A$. Over any $\F_q$, $|(k-1)A|=q-h>q/2$ gives $2(k-1)A=\F_q$, so the Waring number exists. Since $k\mid q-1$ and $1<k<(q-1)/2$ for $h>k$, Winterhof \cite[Lemma 1]{Win} gives $g(k,q)\le\lfloor k/2\rfloor+1\le k-1$, contradicting $-1\notin(k-1)A$.

\head{Other proper models.} If $q,p,k+1$ are not all equal, every proper model over the integers of the unramified extension $K/\Q_p$ with residue field $\F_q$ has a residue-field point. If $p\nmid k$, a smooth point on the standard special fiber lifts by Hensel's lemma. If $k=p^a m$ with $a\ge1$ and $p\nmid m$, take a primitive $p^{a+1}$th root $\zeta$. The $k$th powers of $1,\zeta,\dots,\zeta^{p-1}$ sum to zero. Pad with zeros. The extension $K(\zeta)/K$ is totally ramified by the Eisenstein criterion for $\Phi_{p^{a+1}}(X+1)$. In both cases properness gives the assertion.

\medskip\hrule\smallskip
\pdfbookmark[2]{Relation to other methods}{methods}{\color{navy}\Large\bfseries Relation to other methods}\par

\head{Products and contacts.} The proof for Erd\H os 943 \cite[Lemma 2.1 and \S3]{JAG} counts shared primes once and uses product interpolation. Varying the fibers here requires control of heights on the base.

\head{Proximity.} Compare Silverman on gcd heights \cite[Theorem 6]{Sil} and McKinnon on a diagonal at a fixed place \cite[Theorem 3.1]{McK}. Here the prime varies and $c-1$ applies over the open diagonal.

\head{Geometry.} Compare \cite[Proposition 24]{KX} on horizontal centers and \cite[Theorem 1.2]{HX} on special fibers. Alternatively, for $b>0$ the ample and globally generated $L$ allows \cite[Variant 1.6]{PS} with $H=L$ and $t=1$. The total twist is $a+ab=a(b+1)$.

\head{Verification.} Sutherland's checks \cite{AS} concern (V). Sam's verification covers the quartic case. The deduction on pages 3--10 is separate.\par\endgroup

\clearpage
\begingroup\small
\pdfbookmark[1]{References}{refs}
\renewcommand{\refname}{\color{navy}References\quad\textnormal{\large Arithmetic and prior results}}

\endgroup

\begin{thebibliography}{99}
\setlength{\itemsep}{3.5pt}
\bibitem{LP66} L. J. Lander and T. R. Parkin, \href{https://doi.org/10.1090/S0002-9904-1966-11654-3}{\emph{Counterexample to Euler's conjecture on sums of like powers}}. Bull. Amer. Math. Soc. \textbf{72} (1966), no.~6, 1079.
\bibitem{Elkies88} N. D. Elkies, \href{https://doi.org/10.1090/S0025-5718-1988-0930224-9}{\emph{On $A^4+B^4+C^4=D^4$}}. Math. Comp. \textbf{51} (1988), no.~184, 825--835. See p.~825 and the postscript on p.~834.
\bibitem{HL} G. H. Hardy and J. E. Littlewood, \href{https://doi.org/10.1007/BF01506218}{\emph{Some problems of `Partitio numerorum' (VI). Further researches in Waring's problem}}. Math. Z. \textbf{23} (1925), 1--37.
\bibitem{E36} P. Erd\H{o}s, \href{https://doi.org/10.1112/jlms/s1-11.2.133}{\emph{On the representation of an integer as the sum of $k$ $k$-th powers}}. J. London Math. Soc. \textbf{11} (1936), 133--136.
\bibitem{CP} S. Chowla and S. S. Pillai, \href{https://doi.org/10.1093/qmath/os-7.1.56}{\emph{The number of representations of a number as a sum of $n$ non-negative $n$th powers}}. Quart. J. Math. Oxford \textbf{7} (1936), 56--59.
\bibitem{Mahler} K. Mahler, \href{https://doi.org/10.1112/jlms/s1-11.2.136}{\emph{Note on Hypothesis K of Hardy and Littlewood}}. J. London Math. Soc. \textbf{11} (1936), 136--138.
\bibitem{E65} P. Erd\H{o}s, \href{https://combinatorica.hu/~p_erdos/1965-17.pdf#page=30}{\emph{Some recent advances and current problems in number theory}}. Lectures on Modern Mathematics \textbf{III} (1965), 196--244. See pp. 224--225.
\bibitem{Bloom} T. F. Bloom, \href{https://www.erdosproblems.com/322}{\emph{Erd\H{o}s Problem 322}}. Online problem entry. See also the formal statement below.
\bibitem{FC} {Formal Conjectures contributors}, \href{https://github.com/google-deepmind/formal-conjectures/blob/d99aa058a6ea48ac8c51601ff18f9b929a98a693/FormalConjectures/ErdosProblems/322.lean#L38-L52}{\emph{Erd\H{o}s problem 322, Lean statement}}. 2026. Definition and universal question, lines 38--52. Accessed 15 December 2026.
\bibitem{Sam} {Sam}, \href{https://conjectures.io/results/fb5a0508-d2f1-4611-a899-306847407acd}{\emph{Erd\H{o}s problem 322}}. 2026. Conjectures.io, submission of 13 December, approved 15 December. \href{https://conjectures.io/results/fb5a0508-d2f1-4611-a899-306847407acd/solution/download}{Lean source}, lines 125730--125739.
\bibitem{Marmon} O. Marmon, \href{https://arxiv.org/abs/0912.1527v2}{\emph{Sums and differences of four $k$-th powers}}. Monatsh. Math. \textbf{164} (2011), 55--74. arXiv:0912.1527v2. See Theorems 1.1 and 1.2.
\bibitem{DW} M. Davidson and T. D. Wooley, \href{https://hexagonmath.org/pdf/2612.01182v1}{\emph{Bombieri--Lang, Hypothesis $K^*$, and Waring's problem}}. Hexagon, 2612.01182v1 (2026). Theorem 1.1 and Remark 4.2.
\bibitem{DWS} M. Davidson and T. D. Wooley, \href{https://hexagonmath.org/pdf/2612.01303v1}{\emph{Bombieri--Lang and the main conjecture for systems of diagonal equations}}. Hexagon, 2612.01303v1 (2026). Theorem 1.7.
\bibitem{CD} S. Chow and R. Dietmann, \href{https://hexagonmath.org/pdf/2612.01280v1}{\emph{Birch's theorem in fewer variables}}. Hexagon, 2612.01280v1 (2026). See Theorem 1.1.
\bibitem{JAG} {JustARandomGuy}, \href{https://hexagonmath.org/pdf/2612.01710v1}{\emph{Sums of two powerful numbers and canonical heights of rational maps}}. Hexagon, 2612.01710v1 (2026). Lemma 2.1 and \S3.
\bibitem{V0} P. Vojta, \href{https://arxiv.org/abs/math/9806171v1}{\emph{A more general abc conjecture}}. Int. Math. Res. Not. no.~21 (1998), 1103--1116. arXiv:math/9806171v1. Conjecture 2.3.
\bibitem{V} {OpenAI}, \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/build/main.tex#L223-L296}{\emph{Vojta's conjecture and strong Bombieri--Lang}}. 2026. 11 December, p.~2, Theorem A and the discussion of Weil heights, commit d8a83e95f278. \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/ComparatorChallenges/TruncatedVojta.lean#L282-L292}{Lean statement} and \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Vojta/Main.lean#L44-L65}{proof}.
\bibitem{AS} A. V. Sutherland, \href{https://math.mit.edu/~drew/vojta/}{\emph{Vojta's conjecture and strong Bombieri--Lang, verification status}}. 2026. MIT, 15 December. \href{https://math.mit.edu/~drew/vojta/logs/TruncatedVojta.judge.log}{TruncatedVojta comparator log}.
\clearpage
\pdfbookmark[2]{Geometry and height estimates}{refsgeo}\noindent{\color{navy}\Large\bfseries References\quad\normalfont\large Geometry and height estimates}\par\medskip
\bibitem{Sil} J. H. Silverman, \href{https://arxiv.org/abs/math/0407415v3}{\emph{Generalized greatest common divisors, divisibility sequences, and Vojta's conjecture for blowups}}. Monatsh. Math. \textbf{145} (2005), 333--350. arXiv:math/0407415v3. See Theorem 6.
\bibitem{McK} D. McKinnon, \href{https://arxiv.org/abs/1011.5825v1}{\emph{Vojta's conjecture implies the Batyrev--Manin conjecture for K3 surfaces}}. Bull. Lond. Math. Soc. \textbf{43} (2011), 1111--1118. arXiv:1011.5825v1. Theorem 3.1.
\bibitem{E06} H. Esnault, \href{https://doi.org/10.4007/annals.2006.164.715}{\emph{Deligne's integrality theorem in unequal characteristic and rational points over finite fields}}. Ann. of Math. \textbf{164} (2006), 715--730. With an appendix by P. Deligne and H. Esnault. Proof of Corollary 1.2.
\bibitem{E07} H. Esnault, \href{https://doi.org/10.1016/j.crma.2007.05.017}{\emph{Coniveau over $p$-adic fields and points over finite fields}}. C. R. Math. Acad. Sci. Paris \textbf{345} (2007), 73--76. \href{https://arxiv.org/pdf/0704.1273v1#page=2}{Preprint}, Theorem 1.1.
\bibitem{EX} H. Esnault and C. Xu, \href{https://doi.org/10.1090/S0002-9947-08-04629-1}{\emph{Congruence for rational points over finite fields and coniveau over local fields}}. Trans. Amer. Math. Soc. \textbf{361} (2009), 2679--2688. \href{https://arxiv.org/pdf/0706.0972v1#page=1}{Preprint}, Theorem 1.1.
\bibitem{BCHM} C. Birkar, P. Cascini, C. D. Hacon and J. McKernan, \href{https://doi.org/10.1090/S0894-0347-09-00649-3}{\emph{Existence of minimal models for varieties of log general type}}. J. Amer. Math. Soc. \textbf{23} (2010), 405--468. \href{https://arxiv.org/pdf/math/0610203v2#page=13}{Preprint}, Theorem D.
\bibitem{LM} S. Lyu and T. Murayama, \href{https://arxiv.org/abs/2209.08732v4}{\emph{The relative minimal model program for excellent algebraic spaces and analytic spaces in equal characteristic zero}}. arXiv:2209.08732v4 (2026). Theorem A(0), Lemma 21.3 and Corollary 21.9(ii).
\bibitem{KM} J. Koll\'ar and S. Mori, \href{https://doi.org/10.1017/CBO9780511662560}{\emph{Birational geometry of algebraic varieties}}. 1998. Cambridge Tracts in Mathematics 134. Lemmas 3.38 and 3.39.
\bibitem{Fuj} O. Fujino, \href{https://www.math.kyoto-u.ac.jp/~fujino/2011-47-03-03.pdf#page=25}{\emph{Fundamental theorems for the log minimal model program}}. Publ. Res. Inst. Math. Sci. \textbf{47} (2011), 727--789. Theorems 8.1 and 9.1.
\bibitem{FG} O. Fujino and Y. Gongyo, \href{https://arxiv.org/abs/1009.3996v1}{\emph{On canonical bundle formulas and subadjunctions}}. Michigan Math. J. \textbf{61} (2012), 255--264. arXiv:1009.3996v1. Preprint Theorem 1.2.
\bibitem{Zhang} Q. Zhang, \href{https://doi.org/10.1515/CRELLE.2006.006}{\emph{Rational connectedness of log $\Q$-Fano varieties}}. J. Reine Angew. Math. \textbf{590} (2006), 131--142. \href{https://arxiv.org/pdf/math/0408301v3#page=1}{Preprint}, Theorem 1.
\bibitem{Abr} D. Abramovich, \href{https://www.math.brown.edu/dabramov/GOTTINGEN/claynotes.pdf#page=10}{\emph{Birational geometry for number theorists}}. Lecture notes, Theorem 1.3.4(3).
\bibitem{KX} J. Koll\'ar and C. Xu, \href{https://arxiv.org/abs/1503.08320v2}{\emph{The dual complex of Calabi--Yau pairs}}. Invent. Math. \textbf{205} (2016), 527--557. arXiv:1503.08320v2. Proposition 24.
\bibitem{HX} A. Hogadi and C. Xu, \href{https://arxiv.org/abs/math/0606666v4}{\emph{Degenerations of rationally connected varieties}}. Trans. Amer. Math. Soc. \textbf{361} (2009), 3931--3949. arXiv:math/0606666v4. Theorem 1.2.
\bibitem{DM} Y. Dutta and T. Murayama, \href{https://arxiv.org/abs/1712.08723v3}{\emph{Effective generation and twisted weak positivity of direct images}}. Algebra Number Theory \textbf{13} (2019), 425--454. arXiv:1712.08723v3. Theorem A.
\bibitem{PS} M. Popa and C. Schnell, \href{https://arxiv.org/abs/1405.6125v2}{\emph{On direct images of pluricanonical bundles}}. Algebra Number Theory \textbf{8} (2014), 2273--2295. arXiv:1405.6125v2. Variant 1.6.
\bibitem{Yap} H. P. Yap, \href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/7327ACEBA0D2375FEF1EAB073E3C626E/S0008414X00047969a.pdf/some-addition-theorems-of-group-theory-with-applications-to-graph-theory.pdf#page=3}{\emph{Some addition theorems of group theory with applications to graph theory}}. Canad. J. Math. \textbf{22} (1970), 1185--1195. Theorems 1.6 and 1.7.
\bibitem{Win} A. Winterhof, \href{https://doi.org/10.4064/aa96-4-6}{\emph{A note on Waring's problem in finite fields}}. Acta Arith. \textbf{96} (2001), no.~4, 365--368. Equation (1) and Lemma 1.
\end{thebibliography}
\end{document}